%% file: paper.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=1.03in]{geometry}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{tealA}{RGB}{18,94,108}
\definecolor{ochreA}{RGB}{161,76,27}
\usepackage[hidelinks]{hyperref}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\hypersetup{pdftitle={Point-gap winding of the canonical fermion response without propagation},pdfauthor={Mark Gladden - Astra 6.2}}
\newcommand{\ii}{\mathrm i}\newcommand{\Ad}{\operatorname{Ad}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\wind}{\operatorname{wind}}
\newcommand{\LL}{\mathcal L}\newcommand{\KK}{\mathcal K}\newcommand{\HH}{H_{\mathrm{eff}}}
\newcommand{\RR}{\mathbb R}\newcommand{\CC}{\mathbb C}\newcommand{\ZZ}{\mathbb Z}\newcommand{\QQ}{\mathbb Q}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\title{Point-gap winding of the canonical fermion response without propagation}\author{Mark Gladden - Astra 6.2\\[3pt]\small EQP.ai research laboratory}\date{}
\begin{document}
\maketitle
\begin{abstract}
A matrix reconstructed by inverting a Green function at a fixed frequency need not generate the propagation seen by that Green function. We construct a two-site-periodic chain with one spinless fermion mode per site by conjugating independent onsite relaxation with four layers of number-conserving gates. At infinite temperature the Markov generator is normal and uniformly gapped. Local even observables and odd regression fields remain within a fixed collar at all times. The electron response measures every orbital and, at infinite temperature, has range five in lattice spacings and only six possible complex-frequency poles, all independent of momentum. At infinite temperature and zero external frequency the determinant of the shifted reconstruction winds once for electrons and once for the complete Nambu probe. The electron winding also has an exact certificate at inverse temperature $2\log(101/100)$. We prove two restrictions. Two staggered layers of parity-even two-mode gates dressing parity-preserving onsite product dynamics cannot give the complete Nambu winding. A closed parity-even Hamiltonian with finite local dimension and permanently compact canonical fields cannot give it off its poles at zero broadening. A separate spin construction concerns relaxation after weak Gibbs preparation, not electron propagation.
\end{abstract}

\section{What does a winding of the inverse response measure?}
Fix a real drive frequency and vary crystal momentum. An eigenvalue of the resulting inverse response can describe a loop in the complex plane. Now hold momentum fixed and vary the \emph{frequency}. Poles of this second function govern the time dependence of the measured correlation. These are distinct operations. Our example separates them without leaving out an electron orbital: the first operation gives a nonzero winding, while the second sees only flat poles. At infinite temperature even the retarded response between sites six spacings apart is identically zero.

For a two-site cell write $a,b\in\{0,1\}$, $c_{ra}=c_{2r+a}$, and set
\begin{align}
 C_{ab}(r,t)&=\langle\{c_{0a}(t),c_{rb}^{\dagger}\}\rangle,\qquad
 G^R(k,\omega)=-\ii\int_0^\infty e^{\ii\omega t}\sum_r e^{\ii kr} C(r,t)\,dt,\label{green}\\
 \HH(k,\omega)&=\omega I-G^R(k,\omega)^{-1}.\label{heff}
\end{align}
The odd two-time correlation in \eqref{green} uses fermionic reservoir regression, specified below. A point gap about $E\in\CC$ means invertibility of $\HH(k,\omega)-EI$ at every $k$. We use $\wind f=(2\pi\ii)^{-1}\int_{-\pi}^{\pi}f'(k)/f(k)\,dk$ for a nonvanishing determinant. The orientation $z=e^{\ii k}$ fixes all signs. For comparison, one undressed onsite mode of energy $h$ and decay rate $\gamma$ has $G^R=(\omega-h+\ii\gamma)^{-1}$ and $\HH=h-\ii\gamma$. In that one-dimensional example the reconstructed value is the pole itself. The circuit below breaks this identification without introducing any dispersing pole.

\begin{theorem}[Canonical fermion witness]\label{main}
There is a two-site-periodic chain with one spinless canonical fermion mode per site, a number-conserving four-layer nearest-neighbor circuit, and a number-covariant, completely positive, trace-preserving Markov evolution with bounded-support Hamiltonian terms and jumps with the following properties.
\begin{enumerate}
\item At infinite temperature the full finite-volume Lindbladian is normal in Hilbert--Schmidt norm, with unique stationary state and decay gap $1/10$. Its parity-even sector has gap $1/5$. Open chains and even periodic chains are each unitarily equivalent to the corresponding onsite dynamics.
\item Every local even observable has support at all times within eight lattice spacings of its initial support. The same bound holds for the odd fermionic regression propagator. At $\beta=0$ the bulk electron correlation in \eqref{green} is zero for $|2r+b-a|>5$, and the six possible complex-frequency pole positions are momentum-independent.
\item At $\beta=0$, $\omega=0$ and $E=(2947-3231\ii)/1000$, the determinant of the shifted electron reconstruction has winding $+1$. At the same reference the hole determinant has winding zero, and the complete Nambu determinant has winding $+1$.
\item For the Gibbs family constructed below, with a dissipator satisfying detailed balance, the electron and full Nambu windings of $+1$ persist for all sufficiently small positive inverse temperatures. At $\beta_*=2\log(101/100)$ the electron winding is independently certified to be $+1$.
\end{enumerate}
\end{theorem}

The Hamiltonian and the jumps, including boundary terms, are given below. Completeness in the Nambu assertion means both particle and hole channels on \emph{every} site. It does not mean a basis of the many-body operator algebra, and the reservoirs are not additional measured orbitals. The bulk windings are defined on the periodic infinite chain, not for a momentum assigned to a finite open chain.

The proof uses two descriptions of the same dynamics. In dressed variables it is a product, fixing both support and decay rates. In the elementary fields it mixes one- and three-Majorana operators. Overlap sums reduce the topology to counting disk zeros of a degree-ten polynomial. We first construct the generator and its correlation. Sections~\ref{sec:count} and~\ref{sec:thermal} give the root counts and the Gibbs extension. Section~\ref{sec:obs} gives two obstructions. Section~\ref{sec:spin} treats spin preparation; Section~\ref{sec:boundary} compares open chains and independent numerical checks.

\paragraph{Relation to projection and to skin spectra.}
Topology of a reduced matrix need not characterize a completion. Roccati et al.\ \cite{roccati} obtain emitter topology from photon-mediated interactions. \DJ or\dj evi\'c and Juri\v ci\'c \cite{dj} analyze braid topology produced by projection from a Hermitian parent. Schomerus \cite{schomerus} gives constraints on the visibility of passive spectral effects, and Lee, McDonald and Clerk \cite{lee} distinguish spectral localization from physical relaxation. Equilibrium quasiparticle skin responses in propagating systems are studied by Micallo, Lehmann and Budich \cite{micallo} and by Kaneshiro, Yoshida and Peters \cite{kaneshiro}. Operator mixing in an interacting fermion self-energy is likewise familiar \cite{wang}. Our question is the conjunction of a canonical, all-orbital response with \emph{permanently} bounded propagation, normal relaxation and a strict fixed-frequency point gap. Neither the projection mechanism nor the winding/index correspondence \cite{okuma} is a new principle here.

\section{A product generator in nonlinear canonical variables}
Use dimensionless units, let $n_j=c_j^\dagger c_j$ and let $Z_j=1-2n_j$. The reference Hamiltonian and generator are
\begin{align}
 H_0&=\sum_jh_j(n_j-\tfrac12),\quad h_{2j}=2,\quad h_{2j+1}=-\tfrac12,\quad \gamma=\tfrac1{10},\nonumber\\
 \LL_0(\rho)&=-\ii[H_0,\rho]+\gamma\sum_j(\mathcal D[c_j]+\mathcal D[c_j^\dagger])(\rho),\label{l0}\\
 \mathcal D[l]\rho&=l\rho l^\dagger-\tfrac12\{l^\dagger l,\rho\}.\nonumber
\end{align}
Locality here means locality on physical even observables in the CAR algebra, with the odd two-time function propagated by the regression rule below. The jumps exchange particles with the environment. Their opposite charges and the number-conserving Hamiltonian imply covariance of the generator under global charge rotations. They do not imply conservation of the system particle number.

\paragraph{Parity in regression.}
For an odd insertion the adjoint regression operator at infinite temperature is
\begin{equation}
 \KK_0^\dagger A=\ii[H_0,A]+\gamma\sum_j(-c_j^\dagger A c_j-c_j A c_j^\dagger-A).\label{reg}
\end{equation}
The minus sign is the odd-reservoir regression sign, coming from moving an odd system insertion across a fermionic bath field \cite[Eqs.~(13)--(14), Appendix B]{schwarz}. Equation~\eqref{reg} is not a different state generator. For instance, terms at sites $j\ne l$ cancel on $A=c_l$ in \eqref{reg}. Using $\LL_0^\dagger$ on this odd insertion would instead produce a spurious decay contribution from each other mode.

Order sites from left to right and use the local symbols $I,Z,\sqrt2 c,\sqrt2 c^\dagger$ for an ordered product $B_s$. These strings are orthonormal in normalized Hilbert--Schmidt trace. Define $p_s=2N_Z+N_c+N_{c^\dagger}$ and $\Omega_s=\sum_j h_j q_j$, where $q_j$ is $-1$ for an annihilator, $+1$ for a creator, and otherwise zero. In (physical) even evolution and (regression) odd evolution,
\begin{equation}
 B_s(t)=e^{(-\gamma p_s+\ii\Omega_s)t}B_s.\label{strings}
\end{equation}
Indeed, at an even local factor $I$ or $Z$ the outside odd factors introduce precisely the sign canceled by the regression rule for total odd parity. The local dissipative eigenvalues are then $0,-2\gamma$ respectively. At a local odd factor both recycling terms vanish, leaving $-\gamma$. The onsite commutators add their frequencies. In the \emph{ordinary} adjoint on odd strings the recycling signs for the even local factors are reversed, exchanging $0$ and $-2\gamma$. The total real part is $-\gamma(2N-p_s)$ on $N$ sites. Thus the ordinary generator is diagonal in an orthonormal basis, with a single zero eigenoperator and smallest nonzero decay $\gamma$ (odd degree $2N-1$). The smallest positive even decay is $2\gamma$. The identity state is stationary, and no assertion about an odd density matrix is needed.

\paragraph{The circuit.}
Set $a_j=c_j+c_j^\dagger$ and $b_j=-\ii(c_j-c_j^\dagger)$. For an ordered bond write $a,b,a',b'$ for its four Majoranas and define the Hermitian involutions
\[
 (P_0,\ldots,P_6)=(\ii ab,\ii aa',\ii ab',\ii ba',\ii bb',\ii a'b',-aba'b').
\]
Here $P_6=Z_j Z_{j+1}$. Form $W=W_0W_1W_2W_3$. Within each layer apply on its disjoint bonds the product of $e^{\ii n\pi P_t/8}$ in the order $(t,n)$ in Table~\ref{tab:gates}. Thus $W^\dagger A W$ starts at layer zero.
\begin{table}[ht]
\centering
\begin{tabular}{cll}\toprule
Layer & Left site & Ordered factors $(t,n)$\\\midrule
0 & even & $(6,3)$\\
1 & odd & $(0,6),(2,5),(3,-5),(1,4),(4,4),(5,2)$\\
2 & even & $(0,2),(2,4),(3,-4),(1,5),(4,5),(5,0)$\\
3 & odd & $(0,1),(2,3),(3,-3),(1,6),(4,6),(5,1)$\\\bottomrule
\end{tabular}
\caption{The four layers. The zero angle in layer 2 is displayed to fix the convention.}\label{tab:gates}
\end{table}
The commuting pairs with generators $P_2-P_3$ and $P_1+P_4$ are number-conserving hopping quadratures. The remaining quadratic single factors are onsite phases. The first layer, a density-parity phase, is the only non-Gaussian layer. Each complete layer commutes with total number.

Take $H=WH_0W^\dagger$ and $J_{j,-}=\sqrt\gamma Wc_jW^\dagger$, $J_{j,+}=J_{j,-}^\dagger$. The resulting Lindbladian $\LL=\Ad_W\LL_0\Ad_{W^\dagger}$ is a unitary similarity on operator space. Truncating crossing gates at a physical edge defines the open circuit itself. Normality, the spectrum and primitivity therefore hold at each size for either boundary condition. Indeed even the no-jump operator is $H-\ii\gamma N I/2$ at infinite temperature, since $\sum J^\dagger J=\gamma NI$. It is not the propagator used in \eqref{green}.

For even $A$ one has
\[
 e^{t\LL^\dagger}A=W e^{t\LL_0^\dagger}(W^\dagger A W)W^\dagger .
\]
Each circuit expands the support by at most four sites in either direction, and \eqref{strings} does not expand it at all. The same conjugation and product argument applies to the odd regression propagator. This establishes the all-time collar, independent of $N$. It refers to CAR support, not to the length of an auxiliary Jordan--Wigner spin string. In particular any disjoint odd operators outside the collar anticommute. This exact absence of a tail is a property of the conjugated product family, not of general perturbations of it.

Figure~\ref{fig:collar} distinguishes the circuit collar from the measured correlation range.
\input{plates/one}

\section{The canonical response as a finite resolvent sum}
Write $W^\dagger\sqrt2 c_{0a}W=\sum_s v_{as}B_s$ and use $v^{(r)}_{bs}$ for the coefficients after translation by $2r$ sites. Normalized trace at $\beta=0$ allows cyclic interchange of the two factors in the anticommutator. This cancels the $1/2$ from the two normalized fields. Equations \eqref{green} and \eqref{strings} give
\begin{align}
 C_{ab}(r,t)&=\sum_s v_{as}\overline{v^{(r)}_{bs}}\,
                 e^{(-\gamma p_s+\ii\Omega_s)t},\label{overlap}\\
 R_{ab}(r,\omega)&=\sum_s\frac{v_{as}\overline{v^{(r)}_{bs}}}
                      {\gamma p_s-\ii(\omega+\Omega_s)},\qquad
 G^R(k,\omega)=-\ii R(k,\omega).\label{res}
\end{align}
Here $R(k,\omega)=\sum_r z^r R(r,\omega)$. The first layer maps a single Majorana into a linear combination of degrees one and three: multiplication by a quartic bond word that anticommutes with the Majorana cancels its repeated index. Gaussian conjugations preserve the exterior grade of a Majorana monomial. Every term thus has $p_s=1$ or $3$. Number conservation forces the electron charge $\sum q_j=-1$. Writing $q_A,q_B$ for the total signed charges on even and odd sites yields $\Omega_s=2q_A-q_B/2$.

\begin{lemma}[Accretivity and physical poles]\label{poles}
For real $\omega$ the Hermitian part of $R(k,\omega)$ is positive definite and $\wind\det R(\cdot,\omega)=0$. The electron poles in complex frequency can only be
\[
 2-\ii/10,\quad -1/2-\ii/10,\quad
 2-3\ii/10,\quad -1/2-3\ii/10,\quad
 9/2-3\ii/10,\quad -3-3\ii/10 .
\]
\end{lemma}
\begin{proof}
Group the strings in \eqref{overlap} by $(p,q_A,q_B)$, then by two-site translation orbits. For an orbit representative, let $u_{a,j}$ be the amplitude of its translate by $j$ cells in field $a$. Its contribution before the time factor is
\[
 \sum_{r,j}e^{\ii kr}u_{a,j}\overline{u_{b,j-r}}
 =\widehat u_a(k)\overline{\widehat u_b(k)},\qquad
 \widehat u_a(k)=\sum_j e^{\ii kj}u_{a,j}.
\]
All sums are finite. This outer product is positive semidefinite. Denote the sum at a given triple by $A_{p,q_A,q_B}(k)$. The canonical equal-time relation gives $\sum A=I$. Thus
\begin{equation}
 G^R(k,\omega)=\sum_{p,q_A,q_B}
 \frac{A_{p,q_A,q_B}(k)}{\omega+2q_A-q_B/2+\ii\gamma p}.\label{partial}
\end{equation}
The positive numbers $\gamma p/[(\gamma p)^2+(\omega+\Omega)^2]$ have a positive minimum over the finite set of summands. This bounds the Hermitian part $(R+R^\dagger)/2$ below by that minimum times $I$. The path $(1-u)I+uR$, $0\leq u\leq1$, stays invertible, proving the winding assertion.

For $p=1$, the pairs $(q_A,q_B)$ are $(-1,0),(0,-1)$. For $p=3$ they can also be $(-2,1),(1,-2)$. These exhaust the possibilities because the total charge is $-1$ and the degree is at most three. Each occurs with a nonzero residue in the specified circuit, as can be checked by the finite computation below. Substitution into \eqref{partial} gives the list. A residue may vanish at particular $k$ without introducing a new pole. The list is for electrons; the hole block has the conjugate particle--hole partners.
\end{proof}

\paragraph{Exact evaluation rule.}
Number Majoranas by $2j$ and $2j+1$. Index a monomial by a sorted set $S$; its product with $T$ has index $S\mathbin{\triangle}T$ and sign $(-1)^{\#\{s\in S,t\in T:s>t\}}$. For each involution $P$ in the circuit table and each word $Q$, replace $Q$ by itself if it commutes with $P$. Otherwise use
\[
 e^{-\ii\theta P}Qe^{\ii\theta P}
    =\cos(2\theta)Q-\ii\sin(2\theta)P Q .
\]
Starting from $(a_j+\ii b_j)/\sqrt 2$, apply this rule in layer order to the bonds meeting the current support. Convert sorted words site by site using
\[
 a=c+c^\dagger,\qquad b=-\ii(c-c^\dagger),\qquad ab=\ii Z .
\]
These rules fix every sign and use only $\QQ(\sqrt2,\ii)$. Each of $a=0,1$ gives 162 nonzero ordered string coefficients after collecting like terms. For each $(a,b,r)$ pair equal strings in the expansion at $a$ and the expansion at $2r+b$, multiplying by the complex conjugate coefficient on the right. The radius-four dressing bound requires only $-4\leq r\leq4$. Sum by the triple $(p,q_A,q_B)$ before dividing by the denominator in \eqref{res}. The resulting nonzero records, counted separately for each $(a,b,r)$, are
\[
\begin{array}{c|rrrrrrr}
r&-3&-2&-1&0&1&2&3\\ \hline
\text{records}&2&18&12&24&12&18&2
\end{array}\,.
\]
At each outer translation the surviving entries have $|2r+b-a|=5$. No pair above distance five survives, including after grouping by decay and frequency \emph{before} performing the time integral. Distinct triples in this charge sector label distinct $(p_s,\Omega_s)$. Hence a nonzero outer record cannot cancel for all $t$ against a different exponential. The range is at most five for every $t$ and reaches five for some $t$, not at equal time. Summing the records without their denominators gives $I$ for $r=0$ and zero for every $r\ne0$, also directly checking equal-time CAR.

\section{A disk count at fixed external frequency}\label{sec:count}
Take $\omega=0$ from now on and abbreviate $R(k,0)$ to $R(z)$. For a complex reference $e$ write
\begin{equation}
 F_e(z)=\det[-\ii I-eR(z)],\qquad
 \det(\HH(k,0)-e I)=F_e(z)/\det R(z).\label{num}
\end{equation}
The spectral parameter $e$ is not an argument to the Green function in this equation. By Lemma~\ref{poles} it suffices to count the zeros and poles of the scalar numerator inside $|z|=1$.

\paragraph{Polynomial construction.}
For clarity the coefficients can be formed using only convolutions of seven two-by-two matrices. Put $R(r)=0$ outside $[-3,3]$. For $-6\leq j\leq6$ one has
\begin{align}
 [z^j]F_e
 ={}&-\delta_{j0}+\ii e\,\tr R(j)\nonumber\\
 &+e^2\sum_r\big[R_{00}(r)R_{11}(j-r)-R_{01}(r)R_{10}(j-r)\big].\label{coeff}
\end{align}
At $e=E$ the support endpoints are $\pm5$ and the coefficient at each endpoint is
\begin{equation}
 \frac{3349789328385625+4281208063324375\ii}{162663814577651712}.
\end{equation}
In fact all coefficients in this instance belong to $\QQ(\ii)$ despite the circuit angles. The supplement contains the entire coefficient row, including its constant term. Equations~\eqref{overlap}--\eqref{coeff} and Table~\ref{tab:gates} construct it without fitting values on a grid.

\paragraph{The disk recursion.}
Let $p(z)=z^5 F_e(z)$, of degree ten. Use $z=(3w+1)/(w+3)$, an automorphism of the unit disk, and compute $P(w)=(w+3)^{10}p((3w+1)/(w+3))$. This avoids a tied endpoint comparison; multiplication by the denominator introduces no zero in the closed disk. Clear all rational denominators. For a polynomial $P=\sum_{j=0}^n a_j w^j$ with $P^\#(w)=\sum_{j=0}^n\overline{a_{n-j}}w^j$, form a lower-degree polynomial according to
\[
\begin{array}{c|c|c}
\text{comparison}&\text{definition of }Q&N(P)-N(Q)\\ \hline
|a_n|>|a_0|&wQ=\overline a_n P-a_0 P^\#&1\\
|a_n|<|a_0|&Q=\overline a_0P-a_nP^\#&0
\end{array}\,.
\]
Here $N$ counts roots strictly inside the disk with multiplicity. Multiplication by a nonzero scalar at each step is immaterial. The reduction in the first line follows from cancellation of the constant term, and in the second from cancellation at the leading degree. In our rows the degree drops by exactly one. To justify the count without assuming a point gap, start from the nonzero terminal constant. If $P$ had a boundary zero, then so would $P^\#$ and thus $Q$, a contradiction by backward induction. On the boundary $|P|=|P^\#|$, so each strict comparison allows Rouch\'e's theorem with the term proportional to $P$ dominant. The first row removes one zero at the origin. This is standard Schur root counting.

Figure~\ref{fig:phase} compares the fixed-frequency disk count with the possible physical poles.
\input{plates/two}

\begin{table}[ht]
\centering
\begin{tabular}{lccl}\toprule
Temperature and electron reference & Degrees $10$ through $1$: increments & $N$ & $\wind F_e$\\\midrule
$\beta=0,\ e=E$        & $1\,0\,0\,0\,1\,1\,1\,0\,1\,1$ & 6 & $+1$\\
$\beta=0,\ e=-E^*$     & $1\,0\,0\,1\,1\,0\,1\,0\,0\,1$ & 5 & $0$\\
$\beta=\beta_*,\ e=E$ & $1\,0\,0\,1\,0\,1\,1\,0\,1\,1$ & 6 & $+1$\\\bottomrule
\end{tabular}
\caption{Exact disk certificates. An increment of 0 means $|a_n|^2-|a_0|^2<0$; an increment of 1 means $|a_n|^2-|a_0|^2>0$. In all three cases the Laurent pole order is five.}\label{tab:disk}
\end{table}
Table~\ref{tab:disk} records the strict comparisons, computed from \eqref{coeff}. One can reproduce them by expanding $\sum_{j=0}^{10} [z^j]p\,(3w+1)^j(w+3)^{10-j}$, reversing and conjugating its coefficient row at each step, and comparing squared endpoint norms. For the first two rows these are Gaussian-integer operations after denominator clearing. The third uses the ordered real quadratic field described in Section~\ref{sec:thermal}. Integer witnesses for all three rows accompany the coefficient data. The argument principle and \eqref{num} now give $6-5=+1$ at $E$. This proves strict positivity of the smallest singular value over the compact momentum circle, not a numerical lower bound for it. A refined numerical minimum is about $0.00229340$; a coarse grid can miss it by a large factor.

\paragraph{Completing the particle--hole matrix.}
In the momentum Nambu vector $(c_{ka},c^\dagger_{-ka})_{a=0,1}$ the anomalous blocks vanish by charge covariance and invariant equilibrium. The odd regression map respects adjoints, so the hole correlator in real space is the entrywise conjugate of the electron correlator at the same displacement. Complex conjugation reverses both Fourier phases and the retarded prefactor, giving $G_h^R(k,\omega)=-G_e^R(-k,-\omega)^*$ on the real axis, where the star denotes entrywise conjugation. At zero frequency $\HH^h(k,0)=-\HH^e(-k,0)^*$. Reversing $k$ and conjugating the determinant each reverse its winding. Consequently the hole contribution at $E$ equals the electron contribution at $-E^*$, evaluated in the second row of Table~\ref{tab:disk}. It is zero. The complete four-dimensional Nambu response has winding $+1$.

\begin{cor}[All integers at fixed support radius]
For every $m\in\ZZ$ a finite number of elementary channels per site suffices for determinant winding $m$ at the same external frequency and reference, with the same support collar.
\end{cor}
\begin{proof}
Reflection exchanges $k$ and $-k$. Take $|m|$ independent copies, reflecting each for $m<0$. The complete elementary matrix is block diagonal and determinants multiply. For $m=0$ take the undressed onsite model. Product decay rates keep the uniform gap and parallel circuits keep the depth. The argument allows the number of channels to grow and asserts nothing about arbitrary prescribed response functions.
\end{proof}

\paragraph{What has been eliminated?}
At infinite temperature fix momentum and work in the span of the string-translation channels generated by the dressed fields. This space is finite dimensional by the finite expansion above; its correlation generator $L$ is diagonal with strictly negative real parts in the normalized string basis. Let $P$ project orthogonally onto the measured normalized fields and set $Q=I-P$. The Hermitian part of $QLQ$ on $\operatorname{ran}Q$ is also strictly negative. With a Laplace variable $s$ in the right half-plane, ordinary block elimination gives, on $\operatorname{ran}P$,
\[
 [P(s-L)^{-1}P]^{-1}=s-PLP-PLQ(s-QLQ)^{-1}QLP .
\]
The final term is the frequency-dependent correction in this Schur complement, as in projection methods \cite{mori}. The elementary fields are complete as orbitals and incomplete as a dynamically closed operator space. A change of linear orbital basis merely conjugates their matrix. Measuring the nonlinearly dressed onsite fields instead restores flat product correlations. In particular, inserting a complex eigenvalue of $\HH(k,0)$ into a frequency-independent evolution equation would discard the last term's frequency dependence. The actual electron poles are those of \eqref{partial}, not the eigenvalues obtained by freezing \eqref{heff}.

\section{Positive inverse temperature}\label{sec:thermal}
Keep $W,H_0$ and $\gamma$ fixed and replace the two bare jump rates on site $j$ by
\begin{equation}
 r_{\downarrow,j}=\frac{2\gamma}{1+e^{-\beta h_j}},\qquad
 r_{\uparrow,j}=\frac{2\gamma}{1+e^{\beta h_j}}.\label{rates}
\end{equation}
Their ratio $r_\uparrow/r_\downarrow=e^{-\beta h_j}$ is the Gibbs occupation ratio, including on the odd sites with negative $h_j$. The product state is $\tau_\beta\propto e^{-\beta H_0}$. The jumps are Bohr eigenoperators, and the dissipative transitions are balanced in this state. Conjugating gives the stationary Gibbs state of $H$. At positive temperature the appropriate normality is equilibrium-weighted: the onsite dissipative and Hamiltonian parts commute and are respectively self-adjoint and skew-adjoint in the equilibrium operator metric on even observables. Ordinary Hilbert--Schmidt normality is not required or asserted there.

For an odd insertion $A$, the dissipative contribution of site $j$ to the bare regression generator is
\[
 -r_{\downarrow,j}\big(c_j^\dagger A c_j+\tfrac12\{n_j,A\}\big)
 -r_{\uparrow,j}\big(c_j A c_j^\dagger+\tfrac12\{1-n_j,A\}\big).
\]
At $\beta=0$ the two rates agree and this gives the summand in \eqref{reg}.

Put $m_j=\langle Z_j\rangle_{\tau_\beta}=\tanh(\beta h_j/2)$. In place of $Z_j$ use $Z_j-m_j I$. From \eqref{rates} the centered symbol decays at $2\gamma$ and each $c,c^\dagger$ at $\gamma$. The same product rule including odd regression gives the diagonal propagation \eqref{strings} in the centered basis. To compute a coefficient, first substitute $Z_j=(Z_j-m_j I)+m_j I$ in each transformed field and collect. Strings are mutually orthogonal in both ordered thermal pairings. For a surviving string its anticommutator weight is $(u_s+v_s)/2$, where the factors for $u_s=\langle B_sB_s^\dagger\rangle$ and $v_s=\langle B_s^\dagger B_s\rangle$ are
\[
\begin{array}{l|cccc}
 & I& Z_j-m_jI & \sqrt2 c_j & \sqrt2 c_j^\dagger\\ \hline
u&1&1-m_j^2&1+m_j&1-m_j\\
v&1&1-m_j^2&1-m_j&1+m_j
\end{array}
\]
Indeed, in either ordered product the local odd factors pair with their adjoints across only even paired factors. Since the state is a product, the local norms multiply. In \eqref{res} use the centered amplitudes and multiply each overlap by its anticommutator weight. These weights are positive and constant along two-site translation orbits. The Gram proof of Lemma~\ref{poles} still applies and the equal-time matrix is exactly $I$ by CAR, without a static-Gram inverse.

There are finitely many coefficients, analytic in $\beta$ near zero. The strict point gaps of both blocks are uniform on the compact circle, so they and their windings persist in a common interval at sufficiently small positive $\beta$. This does not by itself imply that any particular positive temperature is in that interval.

For an explicit electron certificate, let $x=101/100$ and $\beta_*=2\log x$. Then
\[
 m_{\rm even}=\frac{x^4-1}{x^4+1}=\frac{4060401}{204060401},
 \qquad m_{\rm odd}=-\frac{x-1}{x+1}=-\frac1{201}.
\]
The centered weights are rational. Repeat \eqref{coeff} with the weighted overlaps. The determinant still has Laurent support $[-5,5]$ but its coefficients need not lie in $\QQ(\ii)$. The all-time collar remains bounded at positive temperature; the sharper five-site correlation range was proved at $\beta=0$. Clear denominators over $\ZZ[\sqrt2,\ii]$ and compare each squared-norm difference $A+B\sqrt2$ exactly. If $A,B$ have opposite signs the result is the sign of $A$ times the sign of $A^2-2B^2$. Same-sign and zero components are decided directly. A convenient reduction of large integers is to multiply the whole coefficient row by the three other field conjugates of its nonzero leading coefficient and divide by the integer component gcd. Polynomial zeros do not change. The last row of Table~\ref{tab:disk} gives six disk roots, five Laurent poles and electron winding $+1$. It gives no exact hole count at $\beta_*$. The corresponding numerical electron singular gap on a $32768$-point grid is about $0.002030$.

This completes the proof of Theorem~\ref{main}. Gibbs equilibrium here is equilibrium of a thermal Markov generator. No finite-bandwidth continuum dilation with the same response at all frequencies, nor any finite-coupling continuum fluctuation--dissipation identity, is inferred from the rates.

\clearpage
\section{Two obstructions}\label{sec:obs}
\begin{prop}[A two-layer bound]
Take one canonical mode per site, parity-preserving onsite product dynamics and a parity-invariant product equilibrium with onsite factors even. Suppose the system and its stationary state are conjugated by a two-site-periodic circuit consisting of two staggered layers of parity-even two-mode gates. Assume the bare dynamics and equilibrium share the two-site period. At a fixed frequency where the response and its inverse exist on the momentum circle, the complete Majorana (equivalently Nambu) inverse response has momentum-independent spectrum and hence zero point-gap winding.
\end{prop}
\begin{proof}
On two modes the even gates act independently on the two parity doublets. Up to a common phase, the two special-unitary parts can be generated by even quadratics: pair creation and annihilation rotate the even doublet, while hopping rotates the odd doublet. Their commutators give the missing diagonal generators. The remaining relative determinant phase is generated by $Z_jZ_{j+1}$. Thus each gate can be written as a Gaussian gate times a bond-parity phase, which commutes with it. This is the matchgate decomposition of Brod and Galv\~ao \cite[Lemma III.1]{brod}.

Write $W=G_e D_e G_o D_o=G_e D_e D_o G_o$, with $D$ the products of bond-parity phases. The first (outer) Gaussian rotates the full vector of elementary fields by a Bloch unitary, on the two-time matrix by similarity. This step uses completeness; a particle-only block in a pairing model need not transform by similarity. For $W'=D_eD_oG_o$, \emph{every odd-layer dimer parity} is conserved by all three factors. The diagonal phases commute with it, and the odd-layer Gaussian acts within disjoint dimers preserving their parity. Therefore each $W'^\dagger c_j W'$ (and its adjoint) is odd under the parity of its own dimer and even under all other dimer parities, even if the operator itself extends beyond that dimer.

The bare regression dynamics commutes with those parity conjugations and the bare state is invariant under them. A cross-dimer two-point function changes sign under flipping the first dimer, so it is zero. In the dimer cell the resulting responses are identical disconnected finite blocks. A change of cell or a final Bloch unitary from $G_e$ cannot change their eigenvalues. The inverse and its spectral shift thus also have a momentum-independent determinant.
\end{proof}

Removing the quartic layer from Table~\ref{tab:gates} leaves a Gaussian conjugation, so all canonical modes together again see flat eigenvalues. Retaining only that layer, or only the first two, also gives zero winding. A numerical control for the particular three-layer prefix has zero winding at $E$ but a nonconstant shifted determinant. A separate three-layer pairing example exhibits a nonzero complete-Majorana winding on a mesh and agrees with dense regression; it is not used as an exact point-gap witness. A search in three-layer number-conserving circuits that found none does not prove a three-layer no-go theorem. Four layers are sufficient here, not proved necessary under number conservation.

\begin{prop}[Closed compact-support obstruction]
Let a translation-periodic closed fermion system have a parity-even, finite-range Hermitian Hamiltonian, finite-dimensional local CAR algebras and a translation-periodic equilibrium state. Suppose the entire time orbit of each elementary field stays in a fixed finite collar of its site for all real times, uniformly in size. There is a finite momentum-independent set of real transition frequencies. At real $\omega$ outside this set, and with broadening removed, the canonical retarded matrix is Hermitian. Whenever it is invertible, its reconstruction has zero point-gap winding about every reference for which a point gap exists.
\end{prop}
\begin{proof}
The linear span of the full time orbits of the finitely many fields in one cell is contained in the finite-dimensional collar algebra. It is invariant under the entire time-translation group. This group acts by isometries in operator norm. Its restriction to the finite-dimensional invariant subspace is therefore uniformly bounded in both time directions. Its generator has purely imaginary spectrum and no Jordan blocks (otherwise some orbit grows in at least one direction). Hence only finitely many real frequencies $\nu_\ell$ occur. Translation commutes with the evolution, giving the same list in every cell.

In the stationary anticommutator inner product, different frequency components are orthogonal: translating both in time multiplies their pairing by a nontrivial phase if their frequencies differ. The same statement works in the quotient by null vectors for a nonfaithful equilibrium. The Bloch spectral weights $A_\ell(k)$ are positive semidefinite Gram matrices; equivalently these are the ordinary grouped Lehmann weights of the anticommutator. They sum to the canonical identity. In particular, a frequency component of a local field still belongs to its collar algebra (spectral projection within the orbit span) and remains odd because the Hamiltonian is even. Anticommutators vanish at disjoint supports. Thus the Bloch weights are finite Laurent sums and are continuous in $k$. With the retarded boundary value prescription,
\[
 G^R(k,\omega)=\sum_\ell\frac{A_\ell(k)}{\omega-\nu_\ell+\ii0}.
\]
Every coefficient multiplying a Hermitian weight is real off the stated exceptional set after taking the zero-broadening limit. Inverting preserves Hermiticity wherever the inverse exists. If $E$ is real and outside the spectrum, the nonzero real determinant has constant sign. If $E$ is nonreal, choose a continuous logarithm of $x-E$ for $x\in\RR$. Functional calculus then supplies a single-valued continuous trace logarithm around the momentum circle. In either case the winding vanishes.
\end{proof}

The exceptions in this proposition are genuine: a Green zero prevents inversion, and a pole is not a regular frequency. Leaving an artificial broadening in a closed finite-pole problem evades, rather than contradicts, the result. Neither propagating closed models nor local algebras of unbounded dimension are excluded by it.

\section{A spin preparation witness with a quadratic certificate}\label{sec:spin}
A related example makes the role of the observable especially clear. It retains all three Pauli polarizations on each site, but its transfer function is not an electronic anticommutator and is not the infinite-temperature commutator susceptibility.

\begin{prop}[Six preparation channels]
There is a two-layer conjugate of independent spin relaxation, normal and primitive at infinite temperature with gap $3/10$, whose complete single-site preparation transfer has inverse winding $-1$ at $\omega=0$, $E_s=-3\ii/4$. The unnormalized single-site correlations at infinite temperature vanish beyond three lattice spacings at all times. The same winding persists for sufficiently small positive $\beta$ for the statically normalized Gibbs-quench preparation response.
\end{prop}
\begin{proof}
Let $H_s=\sum_j Z_j/2$, $\gamma_s=3/10$, and use the onsite adjoint
\[
 \LL_{s,0}^\dagger A=\ii[H_s,A]
             +\frac{\gamma_s}{4}\sum_{j,\alpha=x,y,z}
                     (\sigma_j^\alpha A\sigma_j^\alpha-A).
\]
The local dissipator subtracts the traceless part at rate $\gamma_s$. In the normalized trace basis $I,Z,\sqrt2\sigma^+,\sqrt2\sigma^-$ the onsite eigenvalues are respectively $0,-\gamma_s,-\gamma_s+\ii,-\gamma_s-\ii$. Tensor strings have eigenvalues $-\gamma_s n+\ii q$, where $n$ counts nonidentity factors and $q$ the raising minus lowering factors. This proves the gap, normality and uniqueness for the product. Let the even-bond gate be $U$ and odd-bond gate $V$, with Pauli juxtaposition here denoting a two-site tensor product:
\[
 U=e^{\ii\pi IZ/8}e^{\ii\pi YX/8}e^{\ii\pi ZZ/4},\qquad
 V=e^{\ii\pi ZI/8}e^{\ii\pi ZX/8}e^{3\ii\pi XI/8}.
\]
Conjugate the entire generator by $W_s=(\prod_{\rm even} U)(\prod_{\rm odd} V)$. This is again unitary similarity. For any local observable the all-time support radius is at most four, by the two circuit collars.

Index $A_{ra}$ by spin and physical Pauli component in each two-spin cell. Let $C^s_{ab}(r,t)=2^{-N}\tr[(e^{t\LL_s^\dagger}A_{0a})A_{rb}]$ and $R_s(k)$ its one-sided time integral after spatial Fourier transform. This is the normalized $\beta\to0$ limit of weak Gibbs preparation described below. A literal Gibbs state at $\beta=0$ cannot be perturbed by changing its Hamiltonian. The measured Pauli is traceless, so no stationary-mode integral is present. Expand $W_s^\dagger A_{0a}W_s=\sum_s d_{as}B_s$ in product eigenstrings. In analogy with \eqref{res}, each matching pair contributes $d_{as}\overline{d^{(r)}_{bs}}/(\gamma_s n_s-\ii q_s)$. A common four-site window $[-1,2]$ contains the dressed support for either site of cell zero. Only $r=-1,0,1$ can overlap. The windows are disjoint if $|r|\ge2$, and disjoint traceless strings have zero overlap in product trace. For the remaining cell displacements $|r|\le1$, the two physical sites differ by at most $2|r|+1\le3$. Thus the single-site time response has range at most three. The six equal-time Pauli channels are orthonormal, and $\operatorname{Re}R_s>0$ by the Gram proof. The reconstructed matrix at zero frequency is $-\ii R_s^{-1}$.

The determinant for the shifted numerator reduces to
\begin{equation}
 \det[I-\tfrac34 R_s(z)]=K\,\frac{z^2+u z+v}{z},\qquad
 K<0,\quad 3.58<u<3.59,\quad 5.55<v<5.56 .\label{spinpoly}
\end{equation}
For details of this small exact calculation, conjugate each of $X,Y,Z$ on sites $0,1$ by the factors in the order $U_{0,1}$ then $V_{-1,0},V_{1,2}$, using the involution rule above and $XY=\ii Z$. In expanding the result use
$X=\sigma^++\sigma^-$ and $Y=-\ii(\sigma^+-\sigma^-)$. Form the three six-by-six overlap matrices as above, take their shifted determinant, and multiply by $z$. The resulting polynomial has degree two. Divide by its nonzero leading coefficient to read $u,v$. The coefficients are in $\QQ(\sqrt2)$. The rational enclosure
\[
 1414213562373095/10^{15}<\sqrt2<1414213562373096/10^{15}
\]
(obtained by squaring) gives the strict bounds in \eqref{spinpoly}. On the unit circle $|z^2+uz|\le1+u<v$. Rouch\'e gives zero numerator roots inside and there is one Laurent pole. Since $\det R_s$ has zero winding and the shifted inverse differs by a nonzero constant factor from $(I-3R_s/4)R_s^{-1}$, the desired winding follows.

For finite temperature use $r_\downarrow=\gamma_s/(1+e^{-\beta})$, $r_\uparrow=\gamma_s/(1+e^\beta)$ for the dissipators $\mathcal D[\sigma_j^-]$, $\mathcal D[\sigma_j^+]$, respectively. Add $(\gamma_s/4)\mathcal D[Z_j]$ at every site, then conjugate by the same circuit. The centered longitudinal observable decays at $\gamma_s$, and transverse damping is $\gamma_s/2$ from flips plus $\gamma_s/2$ from dephasing. At $\beta=0$ this reduces to the stated depolarization. For the Gibbs state $\rho$ of the conjugated Hamiltonian prepare instead the Gibbs state with a weak added term $-\epsilon B$, remove it at $t=0$, and measure the relaxation of $A$. Differentiating the Gibbs exponential gives, to first order, $\beta\epsilon$ times
\[
 (B,A(t))_{\rm KM}=\int_0^1\tr\big(\rho^{1-s}\delta B^\dagger
                           \rho^s\delta A(t)\big)\,ds,\quad
 \delta A=A-\langle A\rangle I .
\]
This is a preparation correlation, not the response to a coherent instantaneous pulse. At exactly infinite temperature the trace of a commutator vanishes.

Let $C_\beta$ be the resulting correlation matrix, $S_\beta=C_\beta(k,0)$ its static Gram matrix and $R_\beta$ its time integral. Normalizing the prepared initial value gives $C_\beta(t) S_\beta^{-1}$, hence $H_{\rm rel,\beta}(k,0)=-\ii S_\beta R_\beta^{-1}$. In the centered product basis the eigenstring norm is the product of local factors $1-m^2,1-m,1+m$ for $Z-mI,\sqrt2\sigma^+,\sqrt2\sigma^-$, respectively, times $(1-e^{-\beta q})/(\beta q)$, interpreted as one at $q=0$. Here $m=-\tanh(\beta/2)$. This follows by moving $\rho^s$ past a string of energy charge $q$ and integrating. Replace $Z$ by $Z-mI+mI$ and remove the identity coefficient. The resulting finite sum depends analytically on $\beta$. At $\beta=0$ the normalized trace limit has $S_0=I$ and a strict point gap by \eqref{spinpoly}. Uniform continuity in $k$ proves the claimed persistence.
\end{proof}

As a check in this spin family, at $\beta=0.1$ the \emph{unnormalized} reconstruction also winds $-1$ on a momentum mesh, with sampled singular gap $0.019385$. The Gram inverse above is an analysis operation. The support bound for the measured correlations is not a finite-range claim for their matrix inverse or for every statically normalized kernel. On the control meshes, removing the spin circuit, retaining only its first layer, or omitting coherent precession gives zero winding at $E_s$. The two-layer fermionic obstruction is therefore specific to its CAR parity structure and does not apply to this Pauli preparation protocol.

\section{Boundary and independent checks}\label{sec:boundary}
A finite-range shifted symbol such as $-\ii I-ER(z)$ with a point gap has the usual half-line Toeplitz index (for the conventional Toeplitz operator, minus the winding). Boundary corrections supported in finitely many cells are finite rank and cannot change that index. This is a statement about the \emph{shifted symbol}. To test transfer across a physical open chain, one must truncate the circuit gates at the endpoints, expand the resulting dressed physical fields there, and compute a finite $R_N$. In particular one must not truncate the already inverted bulk matrix and identify it with the finite response.

Figure~\ref{fig:edge} contrasts entries of the physical fermion transfer with singular-vector weights of the shifted spin matrix.
\input{plates/three}

\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}\toprule
Fermion sites $N$ &16&24&40&64&96&160\\
$\sigma_{\min}(-\ii I-ER_N)$ & 0.109& 0.0582& 0.00632& 0.0284& 0.00429& 0.0104\\\midrule
Spin sites $N$ &12&24&48&96& &\\
$\sigma_{\min}(I-3R_{s,N}/4)$ & $1.17\times10^{-4}$& $3.11\times10^{-6}$& $3.89\times10^{-11}$& floor& &\\\bottomrule
\end{tabular}
\caption{Smallest singular values for the shifted open-chain matrices. The spin value at 96 sites is at the floating-point floor.}\label{tab:open}
\end{table}
Table~\ref{tab:open} reports numerical singular values, not fitted decay laws. For fermions the shifted singular values are not monotone. Two numerical roots of the bulk polynomial have moduli near $0.99904$ and $0.99908$. The associated individual factors $z^r$ have lengths $-1/\log|z|$ of order $10^3$ cells, not measured decay lengths of the open chain. These finite chains do not establish an asymptotic skin profile. In the spin example at 48 sites about $91\%$ of the squared norm of the smallest right singular vector lies on the last four sites and $93\%$ of the left on the first four. Neither example has nonzero physical end-to-end transfer on the chains in the table.

The exact CAR, charge, point-gap and pole statements are independent of floating-point diagonalization. As numerical counterchecks, a Majorana implementation and the exact electron symbol agree to within $1.4\times10^{-15}$ on 2048 momenta. On six open-chain modes, a direct Jordan--Wigner odd-regression calculation and the circuit expansion agree entrywise to within $3.2\times10^{-15}$ in the Majorana response matrix. A separate thermal six-mode calculation at five inverse temperatures (including $\beta_*$) agrees with the centered-string formula to within $3.7\times10^{-15}$; the computed Gibbs stationarity residuals are below $5.3\times10^{-18}$. For spins, a dense four-spin check differs from the independent overlap formula by less than $2.1\times10^{-15}$. These checks concern small systems or sampled values. The permanent support bounds are operator identities and the three strict fermion point gaps are certified by the disk counts.

In summary, a complete canonical one-particle measurement can omit the very operators carrying its memory. Here that distinction survives full Nambu completion, exact root counting, and an independent finite-temperature electron test, while the underlying Markov evolution remains conjugate to onsite relaxation. It is the identification of the frozen inverse response with an autonomous physical generator, not the point-gap index of that response, that fails.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed the research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with derivations, literature analysis, computational checks, and manuscript preparation. Some parts of this contribution, but not all, have been checked and understood by a human. The results are presented with written proofs and exact arithmetic certificates. No comprehensive human proof verification or formalization is claimed.

\end{document}

%% file: plates/one.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\scriptsize,line cap=round]
\node[anchor=west,font=\sffamily\bfseries\small] at (0,0) {A\quad Four staggered layers};
\foreach \j in {0,...,6}{
 \draw[gray!46] ({0.6+0.69*\j},-0.70) -- ({0.6+0.69*\j},-3.26);
 \node at ({0.6+0.69*\j},-.45) {\j};
}
\foreach \l/\y in {0/-.92,1/-1.60,2/-2.28,3/-2.96} {
 \pgfmathtruncatemacro{\st}{mod(\l,2)}
 \foreach \n in {0,...,2}{
  \pgfmathsetmacro{\h}{0.6+(\st+2*\n)*0.69}
  \ifnum\l=0\relax
   \filldraw[fill=ochreA!18,draw=ochreA] ({\h-.13},\y-.12) rectangle ({\h+.82},\y+.12);
  \else
   \filldraw[fill=tealA!16,draw=tealA,rounded corners=2pt] ({\h-.13},\y-.12) rectangle ({\h+.82},\y+.12);
  \fi
 }
 \node[anchor=east] at (.24,\y) {$W_{\l}$};
}
\node[anchor=west,align=left] at (.13,-3.77) {Square: bond-parity phase\\Rounded: Gaussian rotation};
\draw[gray!40] (5.52,.18)--(5.52,-3.96);
\begin{scope}[shift={(6.03,0)}]
\node[anchor=west,font=\sffamily\bfseries\small] at (0,0) {B\quad All-time extent};
\node[anchor=west] at (0,-.44) {Distance in lattice spacings};
\draw[gray!55] (.12,-1.03)--(5.52,-1.03);
\foreach \j in {0,4,5,8}{\draw[gray!55] ({.12+.66*\j},-1.03)--++(0,.08);\node at ({.12+.66*\j},-.84) {\j};}
\foreach \j/\y/\cap/\col in {4/-1.4/{Single circuit conjugation}/gray,8/-2.30/{Full dressed evolution (bound)}/tealA,5/-3.20/{Bulk electron range ($\beta=0$)}/ochreA}{
 \draw[\col,line width=2.7pt] (.12,\y)--({.12+.66*\j},\y);
 \node[anchor=west] at (.05,\y-.29) {\cap};
}
\end{scope}
\end{tikzpicture}
\caption{Why there is no growing light cone. (A) Schematic segment of the four staggered layers, listed in the order used to evaluate $W^\dagger A W$; bonds extending outside the segment are not drawn. Table~\ref{tab:gates} specifies the angles. (B) These are site distances, not time traces. The onsite evolution between the two circuit conjugations adds no support, so the collar bound is $4+4$. The sharper five-site range concerns the bulk two-point function at $\beta=0$, not every observable.}\label{fig:collar}
\end{figure}

%% file: plates/two.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\scriptsize,line cap=round]
\begin{scope}[shift={(.68,0)}]
\node[anchor=west,font=\sffamily\bfseries\small] at (-.48,3.77) {A\quad Hold drive frequency fixed};
\node[anchor=west] at (-.48,3.29) {Electron numerator $F_E$: accumulated turns};
\foreach \y/\t in {0/0,1.3/{1/2},2.6/1}{
 \draw[gray!30] (0,\y)--(5.25,\y);\node[anchor=east] at (-.07,\y) {$\t$};
}
\draw[gray] (0,2.76)--(0,-.12)--(5.25,-.12);
\foreach \x/\t in {0/{-1},2.625/0,5.25/1}{\draw[gray] (\x,-.12)--++(0,-.08);\node at (\x,-.41) {$\t$};}
\input{plates/phase}
\node at (2.625,-.85) {Momentum $k/\pi$};
\end{scope}
\draw[gray!40] (6.18,-1.00)--(6.18,3.9);
\begin{scope}[shift={(6.75,0)}]
\node[anchor=west,font=\sffamily\bfseries\small] at (-.23,3.77) {B\quad Vary drive frequency};
\node[anchor=west] at (-.23,3.29) {Possible electron poles in the $\omega$-plane};
\node[anchor=west] at (-.23,2.76) {$\operatorname{Im}\omega$};
\foreach \y/\t in {1.98/{-0.1},.46/{-0.3}}{
 \draw[gray!30] (.75,\y)--(5.64,\y);\node[anchor=east] at (.73,\y) {$\t$};
}
\draw[gray] (.75,2.44)--(.75,-.12)--(5.64,-.12);
\foreach \x/\t in {1.02/{-3},2.46/{-1/2},3.90/{2},5.34/{9/2}}{\draw[gray] (\x,-.12)--++(0,-.08);\node at (\x,-.41) {$\t$};}
\foreach \x/\y in {1.02/.46,2.46/.46,2.46/1.98,3.90/.46,3.90/1.98,5.34/.46}{\fill[ochreA](\x,\y)circle(2.6pt);}
\node at (3.10,-.85) {$\operatorname{Re}\omega$};
\end{scope}
\end{tikzpicture}
\caption{Two different frequency questions at infinite temperature. (A) At $\omega=0$, the unwrapped phase of $F_E(e^{\ii k})$, measured from $k=-\pi$ in turns, increases by one turn overall. The numerical curve uses the stored exact Laurent coefficients; the integer is proved by Table~\ref{tab:disk}, not by this plot. (B) Exact pole positions allowed by the electron resolvent sum, independent of $k$. A particular residue can vanish at a given momentum. The points are not eigenvalues of the frozen inverse matrix.}\label{fig:phase}
\end{figure}

%% file: plates/phase.tex
\draw[tealA,line width=1pt,line join=round] (0.000000,0.000000) -- (0.413040,0.018065) -- (0.835854,0.019295) -- (0.877510,0.023849) -- (0.888725,0.028421) -- (0.896095,0.035300) -- (0.902023,0.049078) -- (0.903946,0.058468) -- (0.905548,0.071236) -- (0.906830,0.088251) -- (0.907791,0.109412) -- (0.908432,0.131569) -- (0.908752,0.146861) -- (0.909073,0.166517) -- (0.909393,0.192571) -- (0.909554,0.208976) -- (0.909874,0.251648) -- (0.910034,0.279769) -- (0.910194,0.314115) -- (0.910355,0.356342) -- (0.910515,0.408264) -- (0.910675,0.471363) -- (0.910835,0.545744) -- (0.911316,0.796482) -- (0.911476,0.868871) -- (0.911636,0.929831) -- (0.911797,0.979823) -- (0.911957,1.020451) -- (0.912117,1.053526) -- (0.912277,1.080651) -- (0.912437,1.103118) -- (0.912758,1.137846) -- (0.913078,1.163192) -- (0.913399,1.182372) -- (0.914040,1.209300) -- (0.915001,1.234053) -- (0.916122,1.251395) -- (0.917564,1.265051) -- (0.919487,1.276056) -- (0.922050,1.284763) -- (0.925255,1.291220) -- (0.934708,1.300012) -- (0.962585,1.306860) -- (1.023788,1.309344) -- (1.695259,1.309000) -- (2.276367,1.315656) -- (2.386436,1.320829) -- (2.409348,1.325574) -- (2.422485,1.333576) -- (2.429535,1.345793) -- (2.431938,1.354616) -- (2.433861,1.366353) -- (2.435303,1.380961) -- (2.436424,1.399593) -- (2.437386,1.426352) -- (2.438026,1.455655) -- (2.438507,1.489505) -- (2.438828,1.521964) -- (2.438988,1.542686) -- (2.439148,1.567446) -- (2.439308,1.597315) -- (2.439468,1.633623) -- (2.439629,1.677928) -- (2.439789,1.731781) -- (2.439949,1.796155) -- (2.440109,1.870432) -- (2.440430,2.033408) -- (2.440590,2.110397) -- (2.440750,2.178232) -- (2.440910,2.235516) -- (2.441071,2.282823) -- (2.441231,2.321601) -- (2.441391,2.353442) -- (2.441551,2.379763) -- (2.441711,2.401719) -- (2.441872,2.420215) -- (2.442192,2.449464) -- (2.442513,2.471395) -- (2.442833,2.488361) -- (2.443634,2.517503) -- (2.444595,2.538772) -- (2.445877,2.556040) -- (2.447479,2.569104) -- (2.449722,2.580009) -- (2.455971,2.594022) -- (2.466385,2.602526) -- (2.496185,2.609470) -- (2.559151,2.612845) -- (2.863243,2.612739) -- (3.119431,2.605487) -- (3.515488,2.586053) -- (3.686279,2.582930) -- (4.310966,2.592236) -- (5.011597,2.594973) -- (5.250000,2.600000);

%% file: plates/three.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\scriptsize,line cap=round]
\node[anchor=west,font=\sffamily\bfseries\small] at (0,4.74) {A\quad Fermion response $R_N$};
\node[anchor=west] at (0,4.28) {Physical open chain, $N=24$};
\begin{scope}[shift={(.74,.26)},x=.151cm,y=.151cm]
\input{plates/heat}
\draw[gray!75] (0,0) rectangle (24,24);
\foreach \j in {1,12,24}{\node[anchor=east] at (-.4,{24.5-\j}) {\j};\node at ({\j-.5},-1.5) {\j};}
\end{scope}
\node[rotate=90] at (.04,2.06) {Site $i$};
\node at (2.55,-.43) {Site $j$};
\draw[gray!40] (5.34,-.55)--(5.34,4.9);
\begin{scope}[shift={(5.95,0)}]
\node[anchor=west,font=\sffamily\bfseries\small] at (0,4.74) {B\quad Spin preparation};
\node[anchor=west] at (0,4.28) {Smallest singular mode, $N=48$};
\begin{scope}[shift={(.13,1.20)}]\input{plates/weights}\end{scope}
\foreach \x/\col/\lab in {.13/tealA/{First 4},1.72/{gray!38}/{Middle 40},3.92/ochreA/{Last 4}}{
 \fill[\col] (\x,.32) rectangle ++(.22,.22);\node[anchor=west] at (\x+.27,.42) {\lab};}
\node[anchor=west] at (.05,-.36) {Each bar sums to unit squared norm.};
\end{scope}
\end{tikzpicture}
\caption{Physical open-boundary checks for two different probes. (A) Shade shows $|(R_{24})_{ij}|$ relative to its maximum, with sites numbered from 1; darker shades mean larger entries; entries below $10^{-13}$ are white. The matrix is computed after truncating the circuit, not after inverting the bulk symbol. (B) Numerical weights of the left and right singular vectors of $I-3R_{s,48}/4$ in the separate spin model. Edge concentration of the shifted operator is not physical transmission between the ends. Neither panel is a fitted length or decay law.}\label{fig:edge}
\end{figure}

%% file: plates/heat.tex
\fill[tealA!25!white] (0,23) rectangle (1,24);
\fill[tealA!55!white] (1,23) rectangle (2,24);
\fill[tealA!14!white] (2,23) rectangle (3,24);
\fill[tealA!21!white] (3,23) rectangle (4,24);
\fill[tealA!19!white] (4,23) rectangle (5,24);
\fill[tealA!1!white] (5,23) rectangle (6,24);
\fill[tealA!55!white] (0,22) rectangle (1,23);
\fill[tealA!72!white] (1,22) rectangle (2,23);
\fill[tealA!25!white] (2,22) rectangle (3,23);
\fill[tealA!1!white] (3,22) rectangle (4,23);
\fill[tealA!26!white] (4,22) rectangle (5,23);
\fill[tealA!14!white] (5,22) rectangle (6,23);
\fill[tealA!13!white] (6,22) rectangle (7,23);
\fill[tealA!14!white] (0,21) rectangle (1,22);
\fill[tealA!25!white] (1,21) rectangle (2,22);
\fill[tealA!17!white] (2,21) rectangle (3,22);
\fill[tealA!41!white] (3,21) rectangle (4,22);
\fill[tealA!14!white] (5,21) rectangle (6,22);
\fill[tealA!14!white] (6,21) rectangle (7,22);
\fill[tealA!1!white] (7,21) rectangle (8,22);
\fill[tealA!21!white] (0,20) rectangle (1,21);
\fill[tealA!1!white] (1,20) rectangle (2,21);
\fill[tealA!41!white] (2,20) rectangle (3,21);
\fill[tealA!89!white] (3,20) rectangle (4,21);
\fill[tealA!19!white] (4,20) rectangle (5,21);
\fill[tealA!26!white] (6,20) rectangle (7,21);
\fill[tealA!14!white] (7,20) rectangle (8,21);
\fill[tealA!13!white] (8,20) rectangle (9,21);
\fill[tealA!19!white] (0,19) rectangle (1,20);
\fill[tealA!26!white] (1,19) rectangle (2,20);
\fill[tealA!19!white] (3,19) rectangle (4,20);
\fill[tealA!30!white] (4,19) rectangle (5,20);
\fill[tealA!39!white] (5,19) rectangle (6,20);
\fill[tealA!14!white] (7,19) rectangle (8,20);
\fill[tealA!14!white] (8,19) rectangle (9,20);
\fill[tealA!1!white] (9,19) rectangle (10,20);
\fill[tealA!1!white] (0,18) rectangle (1,19);
\fill[tealA!14!white] (1,18) rectangle (2,19);
\fill[tealA!14!white] (2,18) rectangle (3,19);
\fill[tealA!39!white] (4,18) rectangle (5,19);
\fill[tealA!83!white] (5,18) rectangle (6,19);
\fill[tealA!19!white] (6,18) rectangle (7,19);
\fill[tealA!26!white] (8,18) rectangle (9,19);
\fill[tealA!14!white] (9,18) rectangle (10,19);
\fill[tealA!13!white] (10,18) rectangle (11,19);
\fill[tealA!13!white] (1,17) rectangle (2,18);
\fill[tealA!14!white] (2,17) rectangle (3,18);
\fill[tealA!26!white] (3,17) rectangle (4,18);
\fill[tealA!19!white] (5,17) rectangle (6,18);
\fill[tealA!30!white] (6,17) rectangle (7,18);
\fill[tealA!39!white] (7,17) rectangle (8,18);
\fill[tealA!14!white] (9,17) rectangle (10,18);
\fill[tealA!14!white] (10,17) rectangle (11,18);
\fill[tealA!1!white] (11,17) rectangle (12,18);
\fill[tealA!1!white] (2,16) rectangle (3,17);
\fill[tealA!14!white] (3,16) rectangle (4,17);
\fill[tealA!14!white] (4,16) rectangle (5,17);
\fill[tealA!39!white] (6,16) rectangle (7,17);
\fill[tealA!83!white] (7,16) rectangle (8,17);
\fill[tealA!19!white] (8,16) rectangle (9,17);
\fill[tealA!26!white] (10,16) rectangle (11,17);
\fill[tealA!14!white] (11,16) rectangle (12,17);
\fill[tealA!13!white] (12,16) rectangle (13,17);
\fill[tealA!13!white] (3,15) rectangle (4,16);
\fill[tealA!14!white] (4,15) rectangle (5,16);
\fill[tealA!26!white] (5,15) rectangle (6,16);
\fill[tealA!19!white] (7,15) rectangle (8,16);
\fill[tealA!30!white] (8,15) rectangle (9,16);
\fill[tealA!39!white] (9,15) rectangle (10,16);
\fill[tealA!14!white] (11,15) rectangle (12,16);
\fill[tealA!14!white] (12,15) rectangle (13,16);
\fill[tealA!1!white] (13,15) rectangle (14,16);
\fill[tealA!1!white] (4,14) rectangle (5,15);
\fill[tealA!14!white] (5,14) rectangle (6,15);
\fill[tealA!14!white] (6,14) rectangle (7,15);
\fill[tealA!39!white] (8,14) rectangle (9,15);
\fill[tealA!83!white] (9,14) rectangle (10,15);
\fill[tealA!19!white] (10,14) rectangle (11,15);
\fill[tealA!26!white] (12,14) rectangle (13,15);
\fill[tealA!14!white] (13,14) rectangle (14,15);
\fill[tealA!13!white] (14,14) rectangle (15,15);
\fill[tealA!13!white] (5,13) rectangle (6,14);
\fill[tealA!14!white] (6,13) rectangle (7,14);
\fill[tealA!26!white] (7,13) rectangle (8,14);
\fill[tealA!19!white] (9,13) rectangle (10,14);
\fill[tealA!30!white] (10,13) rectangle (11,14);
\fill[tealA!39!white] (11,13) rectangle (12,14);
\fill[tealA!14!white] (13,13) rectangle (14,14);
\fill[tealA!14!white] (14,13) rectangle (15,14);
\fill[tealA!1!white] (15,13) rectangle (16,14);
\fill[tealA!1!white] (6,12) rectangle (7,13);
\fill[tealA!14!white] (7,12) rectangle (8,13);
\fill[tealA!14!white] (8,12) rectangle (9,13);
\fill[tealA!39!white] (10,12) rectangle (11,13);
\fill[tealA!83!white] (11,12) rectangle (12,13);
\fill[tealA!19!white] (12,12) rectangle (13,13);
\fill[tealA!26!white] (14,12) rectangle (15,13);
\fill[tealA!14!white] (15,12) rectangle (16,13);
\fill[tealA!13!white] (16,12) rectangle (17,13);
\fill[tealA!13!white] (7,11) rectangle (8,12);
\fill[tealA!14!white] (8,11) rectangle (9,12);
\fill[tealA!26!white] (9,11) rectangle (10,12);
\fill[tealA!19!white] (11,11) rectangle (12,12);
\fill[tealA!30!white] (12,11) rectangle (13,12);
\fill[tealA!39!white] (13,11) rectangle (14,12);
\fill[tealA!14!white] (15,11) rectangle (16,12);
\fill[tealA!14!white] (16,11) rectangle (17,12);
\fill[tealA!1!white] (17,11) rectangle (18,12);
\fill[tealA!1!white] (8,10) rectangle (9,11);
\fill[tealA!14!white] (9,10) rectangle (10,11);
\fill[tealA!14!white] (10,10) rectangle (11,11);
\fill[tealA!39!white] (12,10) rectangle (13,11);
\fill[tealA!83!white] (13,10) rectangle (14,11);
\fill[tealA!19!white] (14,10) rectangle (15,11);
\fill[tealA!26!white] (16,10) rectangle (17,11);
\fill[tealA!14!white] (17,10) rectangle (18,11);
\fill[tealA!13!white] (18,10) rectangle (19,11);
\fill[tealA!13!white] (9,9) rectangle (10,10);
\fill[tealA!14!white] (10,9) rectangle (11,10);
\fill[tealA!26!white] (11,9) rectangle (12,10);
\fill[tealA!19!white] (13,9) rectangle (14,10);
\fill[tealA!30!white] (14,9) rectangle (15,10);
\fill[tealA!39!white] (15,9) rectangle (16,10);
\fill[tealA!14!white] (17,9) rectangle (18,10);
\fill[tealA!14!white] (18,9) rectangle (19,10);
\fill[tealA!1!white] (19,9) rectangle (20,10);
\fill[tealA!1!white] (10,8) rectangle (11,9);
\fill[tealA!14!white] (11,8) rectangle (12,9);
\fill[tealA!14!white] (12,8) rectangle (13,9);
\fill[tealA!39!white] (14,8) rectangle (15,9);
\fill[tealA!83!white] (15,8) rectangle (16,9);
\fill[tealA!19!white] (16,8) rectangle (17,9);
\fill[tealA!26!white] (18,8) rectangle (19,9);
\fill[tealA!14!white] (19,8) rectangle (20,9);
\fill[tealA!13!white] (20,8) rectangle (21,9);
\fill[tealA!13!white] (11,7) rectangle (12,8);
\fill[tealA!14!white] (12,7) rectangle (13,8);
\fill[tealA!26!white] (13,7) rectangle (14,8);
\fill[tealA!19!white] (15,7) rectangle (16,8);
\fill[tealA!30!white] (16,7) rectangle (17,8);
\fill[tealA!39!white] (17,7) rectangle (18,8);
\fill[tealA!14!white] (19,7) rectangle (20,8);
\fill[tealA!14!white] (20,7) rectangle (21,8);
\fill[tealA!1!white] (21,7) rectangle (22,8);
\fill[tealA!1!white] (12,6) rectangle (13,7);
\fill[tealA!14!white] (13,6) rectangle (14,7);
\fill[tealA!14!white] (14,6) rectangle (15,7);
\fill[tealA!39!white] (16,6) rectangle (17,7);
\fill[tealA!83!white] (17,6) rectangle (18,7);
\fill[tealA!19!white] (18,6) rectangle (19,7);
\fill[tealA!26!white] (20,6) rectangle (21,7);
\fill[tealA!14!white] (21,6) rectangle (22,7);
\fill[tealA!13!white] (22,6) rectangle (23,7);
\fill[tealA!13!white] (13,5) rectangle (14,6);
\fill[tealA!14!white] (14,5) rectangle (15,6);
\fill[tealA!26!white] (15,5) rectangle (16,6);
\fill[tealA!19!white] (17,5) rectangle (18,6);
\fill[tealA!30!white] (18,5) rectangle (19,6);
\fill[tealA!39!white] (19,5) rectangle (20,6);
\fill[tealA!14!white] (21,5) rectangle (22,6);
\fill[tealA!14!white] (22,5) rectangle (23,6);
\fill[tealA!1!white] (23,5) rectangle (24,6);
\fill[tealA!1!white] (14,4) rectangle (15,5);
\fill[tealA!14!white] (15,4) rectangle (16,5);
\fill[tealA!14!white] (16,4) rectangle (17,5);
\fill[tealA!39!white] (18,4) rectangle (19,5);
\fill[tealA!83!white] (19,4) rectangle (20,5);
\fill[tealA!19!white] (20,4) rectangle (21,5);
\fill[tealA!26!white] (22,4) rectangle (23,5);
\fill[tealA!19!white] (23,4) rectangle (24,5);
\fill[tealA!13!white] (15,3) rectangle (16,4);
\fill[tealA!14!white] (16,3) rectangle (17,4);
\fill[tealA!26!white] (17,3) rectangle (18,4);
\fill[tealA!19!white] (19,3) rectangle (20,4);
\fill[tealA!27!white] (20,3) rectangle (21,4);
\fill[tealA!40!white] (21,3) rectangle (22,4);
\fill[tealA!1!white] (22,3) rectangle (23,4);
\fill[tealA!21!white] (23,3) rectangle (24,4);
\fill[tealA!1!white] (16,2) rectangle (17,3);
\fill[tealA!14!white] (17,2) rectangle (18,3);
\fill[tealA!14!white] (18,2) rectangle (19,3);
\fill[tealA!40!white] (20,2) rectangle (21,3);
\fill[tealA!100!white] (21,2) rectangle (22,3);
\fill[tealA!25!white] (22,2) rectangle (23,3);
\fill[tealA!14!white] (23,2) rectangle (24,3);
\fill[tealA!13!white] (17,1) rectangle (18,2);
\fill[tealA!14!white] (18,1) rectangle (19,2);
\fill[tealA!26!white] (19,1) rectangle (20,2);
\fill[tealA!1!white] (20,1) rectangle (21,2);
\fill[tealA!25!white] (21,1) rectangle (22,2);
\fill[tealA!44!white] (22,1) rectangle (23,2);
\fill[tealA!52!white] (23,1) rectangle (24,2);
\fill[tealA!1!white] (18,0) rectangle (19,1);
\fill[tealA!19!white] (19,0) rectangle (20,1);
\fill[tealA!21!white] (20,0) rectangle (21,1);
\fill[tealA!14!white] (21,0) rectangle (22,1);
\fill[tealA!52!white] (22,0) rectangle (23,1);
\fill[tealA!90!white] (23,0) rectangle (24,1);

%% file: plates/weights.tex
\fill[tealA] (0.000000000,1.55) rectangle (4.554782772,1.89);
\fill[gray!38] (4.554782772,1.55) rectangle (4.900000000,1.89);
\fill[ochreA] (4.900000000,1.55) rectangle (4.900000000,1.89);
\node[anchor=west] at (0,2.21) {Left vector};
\node[anchor=west,font=\sffamily\scriptsize] at (0,1.32) {93.0\% on first four sites};
\fill[tealA] (0.000000000,0.00) rectangle (0.000000000,0.34);
\fill[gray!38] (0.000000000,0.00) rectangle (0.441626528,0.34);
\fill[ochreA] (0.441626528,0.00) rectangle (4.900000000,0.34);
\node[anchor=west] at (0,0.66) {Right vector};
\node[anchor=west,font=\sffamily\scriptsize] at (0,-0.23) {91.0\% on last four sites};

%% file: paper.bbl
\begin{thebibliography}{99}\small
\bibitem{roccati} F.~Roccati, M.~Bello, Z.~Gong, M.~Ueda, F.~Ciccarello, A.~Chenu and A.~Carollo, \href{https://doi.org/10.1038/s41467-024-46471-w}{Hermitian and non-Hermitian topology from photon-mediated interactions}, Nat.\ Commun.\ \textbf{15}, 2400 (2024).
\bibitem{dj} S.~\DJ or\dj evi\'c and V.~Juri\v ci\'c, \href{https://arxiv.org/abs/2606.06626}{Non-Hermitian crystalline braid topology from Hermitian projection: a zero-mode resonance mechanism}, arXiv:2606.06626 (2026).
\bibitem{schomerus} H.~Schomerus, \href{https://doi.org/10.1103/PhysRevA.106.063509}{Fundamental constraints on the observability of non-Hermitian effects in passive systems}, Phys.\ Rev.\ A \textbf{106}, 063509 (2022).
\bibitem{lee} G.~Lee, A.~McDonald and A.~A.~Clerk, \href{https://doi.org/10.1103/PhysRevB.108.064311}{Anomalously large relaxation times in dissipative lattice models beyond the non-Hermitian skin effect}, Phys.\ Rev.\ B \textbf{108}, 064311 (2023).
\bibitem{micallo} T.~Micallo, C.~Lehmann and J.~C.~Budich, \href{https://doi.org/10.1103/PhysRevResearch.5.043105}{Correlation-induced sensitivity and non-Hermitian skin effect of quasiparticles}, Phys.\ Rev.\ Research \textbf{5}, 043105 (2023).
\bibitem{kaneshiro} S.~Kaneshiro, T.~Yoshida and R.~Peters, \href{https://doi.org/10.1103/PhysRevB.107.195149}{$\mathbb Z_2$ non-Hermitian skin effect in equilibrium heavy-fermion systems}, Phys.\ Rev.\ B \textbf{107}, 195149 (2023).
\bibitem{wang} H.-R.~Wang, Z.~Wang and Z.~Wang, \href{https://doi.org/10.1103/498q-q4fx}{Non-Bloch self-energy of dissipative interacting fermions}, Phys.\ Rev.\ B \textbf{114}, L111107 (2026).
\bibitem{okuma} N.~Okuma, K.~Kawabata, K.~Shiozaki and M.~Sato, \href{https://doi.org/10.1103/PhysRevLett.124.086801}{Topological origin of non-Hermitian skin effects}, Phys.\ Rev.\ Lett.\ \textbf{124}, 086801 (2020).
\bibitem{schwarz} F.~Schwarz, M.~Goldstein, A.~Dorda, E.~Arrigoni, A.~Weichselbaum and J.~von Delft, \href{https://doi.org/10.1103/PhysRevB.94.155142}{Lindblad-driven discretized leads for nonequilibrium steady-state transport in quantum impurity models: recovering the continuum limit}, Phys.\ Rev.\ B \textbf{94}, 155142 (2016).
\bibitem{brod} D.~J.~Brod and E.~F.~Galv\~ao, \href{https://doi.org/10.1103/PhysRevA.84.022310}{Extending matchgates into universal quantum computation}, Phys.\ Rev.\ A \textbf{84}, 022310 (2011).
\bibitem{mori} H.~Mori, \href{https://doi.org/10.1143/PTP.33.423}{Transport, collective motion, and Brownian motion}, Prog.\ Theor.\ Phys.\ \textbf{33}, 423--455 (1965).
\end{thebibliography}
